\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremOne}{Theorem 1}
\newtheorem*{theoremTwo}{Theorem 2}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ez}{e_z}

\title[Angle equations of a continued-fraction class]{Irrational right triangles with finitely many perpendicular beams: the
angle equations of a continued-fraction class are matrix products}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}
\begin{abstract}
In a right triangle with acute angle $\alpha$, write $2\alpha/\pi = 1/(m + G)$ with $m$ an integer and $G \in [0, 1)$. On an
explicit continued-fraction class of values $G^*$, at every scale, the triangles with $G$ near $G^*$ and $m$ large are known to carry
finitely many perpendicular beams, at angles $\alpha(m)$ defined implicitly by the coincidence of two vertex grazes. We show
that, for $m$ beyond a threshold depending on $G^*$, $\alpha(m)$ is a root of an explicit trigonometric equation $-2\cot\alpha\,\operatorname{Im}\sum_k e^{ik\varepsilon}V_k(e^{2i\alpha})
= 1$, $\varepsilon = \pi - 2m\alpha$, whose coefficients are, at the lowest scale, a product of $2 \times 2$ matrices in $z = e^{2i\alpha}$, one per digit, read off
the continued fraction of $G^*$, and at every higher scale a fixed affine image of such a product.
The mechanism is that each cell's exponential sum is a statistic of an Aaronson--Keane walk, on which one step of Ralston's
induction acts by the single matrix $B$. As a first use, the second-order term of the expansion of $\alpha(m)$ is a ratio of
moments of the word at $z = 1$, and at the lowest scale its product with the fourth power of the denominator is a polynomial in
the digits; on the rows of one block it is explicit, and its sign, the side from which the lifted angles approach, changes once
along each row. One of the two families of finite partitions known in closed form is the
case of a single digit: its defining equation is, exactly, a power of the affine map alone.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Consider a right triangle with right angle at $R$ and acute angle $\alpha$ at $O$, and let $L_1$ be the leg opposite $O$.
Billiard trajectories leaving $L_1$ perpendicularly are periodic for almost every starting point and come in countably many
maximal strips, the \emph{beams} of $L_1$; write $n(\alpha)$ for their number \cite{BN}. When $\alpha/\pi$ is irrational,
$n(\alpha) < \infty$ forces $\sigma = 4\cos^2\alpha$ to be a unit of the ring $\Z[\sigma]$ \cite[Thm.~1.1]{BN}, and finite partitions are rare
(at the lifted angles of scale $-1$, Remark~\ref{rem:unit} reads off the word that $e^{2i\alpha}$ is an algebraic unit, so that
$\sigma$ is one too). Write
\[ \frac{2\alpha}{\pi} = \frac{1}{m + G}, \qquad m = \Bigl\lfloor\frac{\pi}{2\alpha}\Bigr\rfloor, \quad G \in [0, 1),
\qquad \varepsilon := \pi - 2m\alpha = 2G\alpha . \]
Two explicit families of irrational angles with $n(\alpha) < \infty$ are known in closed form \cite[Thm.~A]{FPA}:

\begin{theoremA}[{\cite[Thm.~A]{FPA}}]
Let $m \ge 2$. \textup{(F)} For every $J \ge 1$ the equation
\begin{equation}\label{eq:F}
(-1)^J\cos\alpha\,\sin\bigl((2J+1)m\alpha\bigr) = \sin\bigl((m-1)\alpha\bigr)
\end{equation}
has exactly one root with $0 < \varepsilon < \pi/(2mJ+1)$; there $\alpha/\pi \notin \Q$ and the leg is tiled by $J$ fans.
\textup{(ST)} For every $j \ge 1$ with $m \ge \max(2, j+1)$ the equation
\begin{equation}\label{eq:ST}
2\cos\alpha\,\sin(j\alpha)\,\sin\bigl((2m-j+1)\alpha\bigr) + \sin^2\alpha - 2\sin^2(j\alpha) = 0
\end{equation}
has exactly one root in $(\pi/(2m+1), \pi/(2m))$; there $\alpha/\pi \notin \Q$ and the leg is tiled by $j$ fans.
\end{theoremA}

As $m \to \infty$ with $G$ fixed the triangle flattens and the beams are governed by a piecewise isometry $T_G$ of $\Z \times
\R$ \cite{TGI}; its \emph{finite points} are the $G$ at which the leg falls into finitely many \emph{cells}. A finite point
satisfying a non-degeneracy condition \emph{lifts} \cite[Thm.~1]{FPC}: for every large $m$ there is an angle $\alpha(m)$ in
panel $m$ with $n(\alpha(m)) < \infty$ and one fan for each cell, and $\alpha(m)$ is irrational unless it is exactly
$\pi/(2(m + G^*))$. The angle is the solution of the \emph{gluing equation} $\gamma = 0$ of one cell: the launch heights at which
an image of the vertex $A$ and an image of $O$ are grazed must coincide. In \cite{FPC} this is an implicit equation, solved by
the implicit function theorem near $\alpha = 0$; along it $G = G^* + \kappa/m^2 + O(m^{-3})$ with an explicit $\kappa$.

The finite points on the bottom strip of each scale whose cells stay at that scale form an explicit continued-fraction class
\cite[Thm.~1]{TGIII}, all of whose points lift \cite[Thm.~1(2)]{FPC}. With $\xi := 1/(2G)$, the scale $K \ge -1$ is
$(K+1)(K+2) < \xi < (K+2)(K+3)$ and the class is
\begin{equation}\label{eq:rule}
\xi^* = [c_K; a_1, \dots, a_n], \qquad n \text{ odd},\quad a_1 \text{ odd}, \quad a_2, \dots, a_n \text{ even},
\end{equation}
with $c_K := (K+2)(K+3) - 1$
(last digit at least $2$). At the lowest scale $K = -1$ it is $G^* = \frac12 - \vartheta^*/4$ with
\begin{equation}\label{eq:theta}
\vartheta^* = [0; c_1, c_2, \dots, c_{2n}], \qquad c_{2i} = 4m_i \ (1 \le i < n), \quad c_{2n} = 4m_n + 1,
\end{equation}
$c_{2i-1} \ge 1$, $m_i \ge 1$ for $i < n$ and $m_n \ge 0$ \cite[Thm.~2 and Rem.~3.2]{TGIII}. The one-digit row $\vartheta^* =
[0; j-1, 1] = 1/j$ is $G^* = \frac12 - 1/(4j)$, the limit of the family (ST) \cite[Cor.~5.3]{FPC}.

This paper writes the gluing equation of the class as an explicit trigonometric polynomial, defined at every $\alpha$, whose zero
set near $\alpha = 0$ is the gluing curve. Put
\[ z := e^{2i\alpha}, \qquad w := e^{i\varepsilon}, \qquad u := (1, -1), \qquad \ez := (2z, -(1+z)), \]
let $B$ be the linear map of $\C^2$ with $B\ez = z\ez$ and $Bu = u + \ez$, i.e.
\[ B = \frac{1}{z - 1}\begin{pmatrix} -(1 + 3z) & -2z(1 + z) \\ 2(1 + z) & z(z + 3) \end{pmatrix}, \qquad \det B = z, \quad
\operatorname{tr} B = 1 + z, \]
and put $Z := \operatorname{diag}(1, z)$ and $f(V) := u - BV$. Since $B^c u = u + [c]_z\ez$ with $[c]_z = (z^c - 1)/(z - 1)$,
in the basis $(\ez, u)$ the entries of $B^c$ are $q$-integers in $z$.

\begin{theoremOne}
Let $G^* = \frac12 - \vartheta^*/4$ with $\vartheta^*$ as in \eqref{eq:theta}, and put
\begin{equation}\label{eq:word}
V(\vartheta^*) := f^{c_1}Z^{m_1}f^{c_3}Z^{m_2}\cdots f^{c_{2n-1}}Z^{m_n}f(0) \in \Z[z, z^{-1}]^2 .
\end{equation}
Then, near $(e, \alpha) = (e^*, 0)$ with $e := \varepsilon/\alpha$ and $e^* := 2G^*$, the gluing curve of $G^*$ is the zero set of
\begin{equation}\label{eq:glue1}
T(\varepsilon, \alpha) := -2\cot\alpha\,\operatorname{Im}\bigl[V_0(z) + e^{i\varepsilon}V_1(z)\bigr] - 1 .
\end{equation}
In particular, for every $m$ beyond the threshold of \cite[Thm.~1]{FPC}, explicit for each point \cite[Prop.~4.5]{FPC}, the angle $\alpha(m)$ at which $G^*$ lifts in panel $m$
is the root near $\pi/(2(m + G^*))$ of the trigonometric polynomial equation
\begin{equation}\label{eq:glue1m}
-2\cot\alpha\,\operatorname{Im}\bigl[V_0(e^{2i\alpha}) - e^{-2im\alpha}V_1(e^{2i\alpha})\bigr] = 1 .
\end{equation}
\end{theoremOne}

For small $m$ the polynomial can have other roots in the panel; the lifted angle is the one on the branch through $(e^*, 0)$,
which for large $m$ is the only root in the panel (Corollary~\ref{cor:tilingclass} and the paragraph after its proof), and only beyond a threshold that depends on the point and is not uniform on the class
(Remark~\ref{rem:scope}).

The word is read off the continued fraction directly: odd-place digits are exponents of $f$, even-place digits divided by $4$
(rounded down, for the last) are exponents of $Z$, and the class rule \eqref{eq:theta} is exactly the integrality of these exponents. More precisely,
$T(\varepsilon, \alpha)$ is the gluing gap $\gamma$ of \cite{FPC} up to sign, identically (Corollary~\ref{cor:tilingclass}), and
$V(\vartheta^*)$ is the alternating sum over the cells of their exponential sums (Section~\ref{sec:tiling}).

\begin{example}\label{ex:56}
$\vartheta^* = [0; 1, 5] = \frac56$, $G^* = \frac7{24}$: here $V = fZf(0) = f(Zu) = (-2z(z + 2),\ z^2 + 4z + 1)$, and
\eqref{eq:glue1m} reads
\[ 2\cot\alpha\,\bigl[2\sin 4\alpha + 4\sin 2\alpha - \sin((2m - 4)\alpha) - 4\sin((2m - 2)\alpha) - \sin(2m\alpha)\bigr] = 1 .
\]
With $\alpha = \pi/(2m + e)$ the bracket is $(4 - 6e)\alpha + O(\alpha^3)$, so the root has $e \to \frac7{12}$, i.e.\ $G \to
G^* = \frac7{24}$.
\end{example}

At higher scales the cells first climb a ladder of $K + 2$ levels and then follow the same walk; the word survives behind a
fixed linear map. Its origin is one line: at scale $K$ each visit of the walk is followed by $c_K - 1$ more drift steps than at
scale $-1$, which add $(c_K - 1)H = (c_K - 1)((1 + z)U - 1)$ to the pair (Theorem~\ref{thm:K}); the constants collect the ladders of
the ascent and the descent.

\begin{theoremTwo}
Let $K \ge 0$, $\xi^* = [c; a_1, \dots, a_n]$ in the class \eqref{eq:rule}, $c = c_K$, $\mathcal T_K := (c + 1)/2 = 1 + (c - 1)/2$
\textup{(}the $c - 1$ extra drift steps per visit of the walk\textup{)}, and put
\[ \mathcal W := Z^{a_2/2}f^{a_3/2}Z^{a_4/2}\cdots f^{a_n/2}(0). \]
Then the gluing curve of $G^* = 1/(2\xi^*)$ is the zero set, near $(e, \alpha) = (e^*, 0)$, of
\[ T(\varepsilon, \alpha) := -2\cot\alpha\,\operatorname{Im}\Bigl[\sum_{k \in \Z} e^{ik\varepsilon}V_k(z)\Bigr] - 1, \]
\[ (V_0, V_1) = \bigl(Z - \mathcal T_K(B + Z)\bigr)f^{(a_1-1)/2}(\mathcal W) + b, \]
where $b \in \Z^2$ and the $V_k \in \Z$, $|k| \ge 2$ \textup{(}$V_k = 0$ for $k > K + 2$ or $k < -(K+2)$\textup{)}, are the
explicit constants of Theorem~\ref{thm:K}. So $\alpha(m)$ is, for large $m$, the root near $\pi/(2(m + G^*))$ of an explicit
trigonometric polynomial equation.
\end{theoremTwo}

At $K = -1$ the same formula holds with $\mathcal T_{-1} = 1$, $b = 0$ and no $V_k$ with $|k| \ge 2$: then $Z - (B + Z) = -B$ and
$(-B)f^{(a_1-1)/2}(\mathcal W) + u = f^{(a_1+1)/2}(\mathcal W)$, which is \eqref{eq:word} written in the digits of $\xi^* = [1; a_1, \dots, a_n]$
\cite[Rem.~3.2]{TGIII}. Explicitly, for $\vartheta^*$ as in \eqref{eq:theta},
\[ \xi^* = [1;\ 2c_1 - 1,\ 2m_1,\ 2c_3,\ 2m_2,\ \dots,\ 2c_{2n-1},\ 2m_n,\ 2] \quad (m_n \ge 1), \]
while for $m_n = 0$ the last three digits $2c_{2n-1}, 0, 2$ are replaced by $2c_{2n-1} + 2$ ($a_1 = 2c_1 + 1$ if $n = 1$). Indeed
$\xi^* = 2/(2 - \vartheta^*) = 1 + 1/(2c_1 - 1 + 2t_1)$ with $\vartheta^* = 1/(c_1 + t_1)$, and $2/(c + x) = 1/(c/2 + x/2)$,
$\frac12/(c + x) = 1/(2c + 2x)$: down the continued fraction the digits are alternately halved (even places, $c_{2i} = 4m_i$) and
doubled (odd places), and the last, $2/(4m_n + 1) = [0; 2m_n, 2]$, is $2$ when $m_n = 0$.

The family (ST) of Theorem~A is the shortest word: its equation \eqref{eq:ST} is, exactly and at every $\alpha$, the
tiling form of the one-generator word $f^j$ (Example~\ref{ex:ST}). The corners of the family (F) are not class points; their
equation \eqref{eq:F} is the tiling form of a ladder of cells, in which $z$ does not appear (Remark~\ref{rem:F}).

\subsection*{What the product adds}
The gluing equation of a class point was already a finite sum over the hits of its cells. What the product adds is that the
renormalization of the leg acts on these sums by one fixed matrix, so that every quantity read off the sums is computed along the
continued fraction, one digit at a time, instead of along an itinerary of length about $q$. The first such quantity is the
coefficient $e_2$ of the expansion $e = e^* + e_2\alpha^2 + O(\alpha^4)$ of the gluing curve, which gives $G = G^* +
\pi^2e_2/(8m^2) + O(m^{-3})$ along the lifted angles \cite{FPC}: it is a ratio of moments of the word at $z = 1$
(Corollary~\ref{cor:e2}), and at the lowest scale $q^4e_2$ is a polynomial in the digits. On the rows $[0; c, 4m_1 + 1]$ it is
explicit, and the lifted angles approach $G^*$ from above for $m_1$ below about $4c^3$ and from below beyond
(Corollary~\ref{cor:oneblock}). Beyond the billiard, $(B, Z)$ is a
deformation, with parameter $z$ on the unit circle, of a pair of parabolic integer matrices, of the same shape as the $q$-deformed
rationals but not the same pair (Related work); through the gluing sum it acts on $w$ as the rotation group of a hyperbolic
triangle with angles $(\alpha, \alpha, 0)$ (Remark~\ref{rem:group}).

\subsection*{The idea}
By time reversal \cite[Lemma~3.3]{FPA} each fan is symmetric about half its \emph{reversal centre} $\rho$, and the centre is
an exponential sum over the fan's hits, $\rho = -2\cot\alpha\operatorname{Im}P(w, z)$ (Lemma~\ref{lem:centre}). Down the leg from
its top, each junction is shared and each cell is symmetric, so the ends telescope; they meet at the gluing cell, and the
gluing gap becomes the alternating sum of all the centres (Lemma~\ref{lem:tiling}). This replaces a partial sum along one
itinerary, which does not renormalize, by whole-word sums, which do. On the class the core of every cell follows the
Aaronson--Keane walk of a rotation \cite{AK, AK26, TGII}, and a cell's exponential sum is a statistic of that walk, the
generating function of its heights in $z$ (Lemma~\ref{lem:pairwalk}). Ralston's induction $\theta \mapsto \theta/(1 - 2\theta)$
\cite[\S3]{Ral}, in the one-step form of \cite[Thm.~26]{Hoo13}, which drives the renormalization of the leg along the continued fraction \cite[Prop.~4.1]{TGIII}, acts on these
statistics by the single matrix $B$ (Lemma~\ref{lem:ralstonstat}), and the flip $\theta \mapsto 1 - \theta$ by an explicit
substitution (Lemma~\ref{lem:flipstat}). One odd digit is one Ralston step, and one block of an even digit $4m$ is $m$ Ralston
steps between two flips, which comes out as $BZ^m$.

\subsection*{Related work}
Writing a vertex-graze condition as a trigonometric polynomial in the angles read off a billiard word is classical: these are
Schwartz's defining functions of orbit tiles \cite[\S2.7]{Sch09}, and Hooper and Schwartz give closed forms of this kind for word
families near the angles $\pi/(2n)$ \cite[\S3]{HS09}; Lemma~\ref{lem:centre} and Example~\ref{ex:ST} are of this shape. What is new
here is the tiling of the gluing gap into whole-cell sums and their renormalization. The product shape, continued-fraction digits as
powers of two fixed $q$-deformed $2 \times 2$ matrices each conjugate, up to scale, to $\operatorname{diag}(1, q^{\pm1})$, is that of the $q$-deformed rationals of Morier-Genoud and Ovsienko \cite[Prop.~4.5]{MGO20},
studied on the unit circle $|q| = 1$ by Etingof \cite[\S7]{Eti25}. Our pair is a different one: the invariant
$\operatorname{tr}(B^{-1}Z)/\sqrt{\det(B^{-1}Z)}$ is $-2$ at every $z$, while for the pair of \cite[Def.~4.4]{MGO20} it is $1$
(Remark~\ref{rem:group}). The mechanism, generating functions $\sum Z^{\varphi_j}$ of the heights of the same Aaronson--Keane
walk at a fixed $Z$ on the unit circle, renormalized along a continued fraction by level-independent recursions with
Dirichlet-kernel entries, is in Aaronson, Bromberg and Nakada \cite[\S3]{ABN17}, and in matrix-cocycle form in \cite{ABC18}.
There the continued fraction is the backward one of $2\alpha$ with a parity automaton, the steps marked by the parity sequence are
anti-holomorphic ($Z \mapsto Z^{-1}$), there is no affine term, and the use is the norm of the sums; here Ralston's induction acts by one fixed
holomorphic matrix, the product is affine and closed, and its value is an equation for an angle.

\subsection*{Organisation}
Section~\ref{sec:tiling} writes the gluing equation as an alternating sum of reversal centres. Section~\ref{sec:one} proves
Theorem~1, Section~\ref{sec:K} Theorem~2, and Section~\ref{sec:e2} reads off $e_2$. Section~\ref{sec:remarks} collects remarks on the
group $\langle B, Z\rangle$ and on where the single word stops. Every statement is proved by hand, except the simplification of the closed form in Corollary~\ref{cor:oneblock}, a symbolic
computation. The computations described in
Appendix~\ref{app:computer} check each lemma against direct computation and are not part of the proofs.

\subsection*{What is used from the companion papers}
From \cite{FPC}: the setting (\S2: the polygon $\mathcal P$, the step recursion and time reversal, after \cite[\S3]{FPA}), the limit
calculus and its dictionary with $T_G$ (\S3, \cite[Lemma~2.5]{TGI}), non-degeneracy, the gluing curve and the lift
(Definition~4.1, Theorem~4.4), and the cells at a class point (Lemma~5.1 $=$ \cite[Lemma~3.5]{TGIII}). From \cite{TGII}: the
first pair below $\frac12$ (Lemma~3.1). From \cite{TGIII}: the class (Theorem~1, Theorem~2, Remark~3.2), the renormalization
(Proposition~4.1) and the lemmas of Ralston's chain (Appendix~A, Lemmas~A.1--A.3), the corners (Proposition~3.3). From
\cite{AK26}: the walk, its cells and Ralston's rules (\S2, Lemma~2.1). The facts we use from inside the companions' proofs are
stated here, with their sources, as Lemmas~\ref{lem:facts} and~\ref{lem:cellsK}; in addition, Propositions~\ref{prop:odd}
and~\ref{prop:block} follow the chain of rotations in the proof of \cite[Prop.~4.1]{TGIII} (its Lemmas~A.1--A.3), whose steps are
recalled where they are used.

\section{The gluing equation as an alternating sum}\label{sec:tiling}

\emph{Coordinates.} One parameter carries several names, each natural in one place: $G$, with $2\alpha/\pi = 1/(m + G)$; $e :=
2G$ and $\varepsilon := e\alpha = \pi - 2m\alpha$, with $w = e^{i\varepsilon}$, in which all statements about the gluing curve are
made, near $(e, \alpha) = (e^*, 0)$; $\xi := 1/(2G)$, whose continued fraction defines the class \eqref{eq:rule}; at the lowest
scale $\vartheta := 2 - 4G$, the variable of \eqref{eq:theta}, and the rotation $\theta_G := 1/(2G) - 1$ of the walk; at scale $K
\ge 0$ the rotation $\theta_0 := \xi - c_K$ of the walk.

We use the setting of \cite[\S\S2--3]{FPC}. In panel $m$ a beam is a sequence of side steps $\Delta_\nu = \pm(m +
\delta_\nu)$ in the unfolded polygon $\mathcal P$; along it, with launch height $s$, $\psi_0 = 0$ and $p_0 = s$,
\begin{equation}\label{eq:recursion}
\psi_\nu + \psi_{\nu-1} \equiv \pi - 2\Delta_\nu\alpha, \qquad p_\nu = -p_{\nu-1} + 2\cot\alpha\,\sin\psi_\nu, \qquad t_\nu =
\frac{p_\nu - p_{\nu-1}}{2\cos\psi_\nu},
\end{equation}
where $\psi_\nu$ is the incidence, $p_\nu$ the moment after hit $\nu$ and $t_\nu$ the offset of hit $\nu$ on its side
\cite[(2.1)]{FPC}. Every incidence has the form $\psi_\nu = k_{0,\nu}\pi + k_{1,\nu}\varepsilon + k_{2,\nu}\alpha$ with $k_0, k_2$
even \cite[\S3]{FPC}. The step sequence of every cell of $T_G$ is a palindrome \cite[Prop.~0]{TGI}, so in every panel its
incidences are palindromic and it closes with a perpendicular hit $\psi_\ell = 0$, $\ell$ even \cite[\S4]{FPC}.

\begin{definition}\label{def:pair}
The \emph{exponential sum} of a step sequence closing at hit $\ell$ is
\[ P(w, z) := \sum_{\nu = 1}^{\ell} (-1)^\nu w^{k_{1,\nu}}z^{k_{2,\nu}/2} = \sum_k w^kP_k(z), \]
a Laurent polynomial; $P_k$ collects the hits with $k_1 = k$. When only $k_1 \in \{0, 1\}$ occur we write $P = (P_0, P_1)$ and call
it the \emph{pair} of the step sequence.
\end{definition}

\begin{lemma}\label{lem:centre}
For a palindromic step sequence of even length $\ell$ the reversal centre $\rho := p_{\ell-1}(s) + s$ of \cite[Lemma~2.5]{FPC} is
\[ \rho = -2\cot\alpha\,\operatorname{Im}P(e^{i\varepsilon}, e^{2i\alpha}), \]
identically in $\alpha$ and $\varepsilon$.
\end{lemma}

\begin{proof}
By \eqref{eq:recursion}, $p_{\ell-1} = (-1)^{\ell-1}s + \sum_{\nu=1}^{\ell-1}(-1)^{\ell-1-\nu}2\cot\alpha\sin\psi_\nu$; with $\ell$
even, $\rho = -2\cot\alpha\sum_{\nu=1}^{\ell-1}(-1)^\nu\sin\psi_\nu$. Since $k_0$ and $k_2$ are even, $e^{i\psi_\nu} =
w^{k_{1,\nu}}z^{k_{2,\nu}/2}$, and the term $\nu = \ell$, where $\psi_\ell = 0$, is real.
\end{proof}

\emph{Shapes and non-degeneracy} \cite[\S4]{FPC}. A \emph{shape} is a step sequence ending in a perpendicular hit. In panel $m$
it is realised on an interval of launches cut out by finitely many \emph{constraints}: $0 < s < 1$, $|t_\nu| < 1$, prescribed signs
of the moments $p_{\nu-1}$, and $\cos\psi_\nu > 0$. Each is affine in $s$ with coefficients analytic in $(e, \alpha^2)$, $e =
\varepsilon/\alpha$ \cite[Lemma~3.2]{FPC}, and is \emph{tight} where it holds with equality; for a constraint $X$ write $s_X(e,
\alpha)$ for the launch height at which it is tight. At $\alpha = 0$ the shapes realise the cells of $T_G$. A finite point $G^*$
whose cells are realised by the shapes $D_0, \dots, D_{N-1}$, bottom to top, is \emph{non-degenerate} \cite[Def.~4.1]{FPC} if:
(H1) the cells tile $(0, 1)$ in order; (H2) one cell $D_g$, the \emph{gluing cell}, has a \emph{designated pair} of distinct tight
constraints at each end, an $A$-graze $t_\nu = \pm1$ and an $O$-graze $p_\nu = 0$ at one end and their images under time reversal
at the other (further constraints tight there are allowed, subject to (H5) below), while every other end in $(0, 1)$ of a cell has exactly one tight constraint; (H3) at every junction in $(0, 1)$ the
two adjacent shapes share their first $\nu - 1$ steps and at hit $\nu$ either take adjacent steps, so that the common end is a
vertex, or both have $p_{\nu-1} = 0$, and at an end of the gluing cell this constraint is a member of the designated pair; (H4)
the difference $\gamma$ of the launch heights at which the two members of the designated pair are tight has $\partial_e\gamma(e^*,
0) \ne 0$, so that its zero set near $(e^*, 0)$ is an analytic curve, the \emph{gluing curve}. (A fifth condition (H5) of
\cite{FPC}, positivity of the remaining constraints, is needed for the lift, not here.)

Let $G^*$ be non-degenerate. Time reversal
\cite[Lemma~2.5]{FPC} maps the constraints of a shape to constraints of the same shape, $X \mapsto X'$, with $s_{X'} = \rho - s_X$.
At the ends of the leg we use the constraint $p_0 = s > 0$, tight at $s = 0$, and its image, tight at $s = \rho$; the end $s = 1$ of
the leg is the image of an $A$-graze $t_\ell = -1$ at the closing hit \cite[Def.~4.1 (H2)]{FPC}.

\begin{lemma}[Tiling form]\label{lem:tiling}
Suppose that at the two ends of the gluing cell the shared constraints of \textup{(H3)} \textup{(}or the end of the leg, if $g = 0$
or $g = N - 1$\textup{)} are a member $X$ of the designated pair at one end and the reversal image $Y'$ of the other member $Y$ at
the other. Then, with $\rho_j$ the reversal centre of $D_j$,
\[ T := \sum_{j=0}^{N-1}(-1)^{N-1-j}\rho_j - 1 = \pm(s_X - s_Y) = \pm\gamma \]
identically in $(e, \alpha)$ near $(e^*, 0)$. So the gluing curve of $G^*$ is the zero set of $T$.
\end{lemma}

\begin{proof}
For $j \ne g$ each end of $D_j$ in $(0, 1)$ has exactly one tight constraint at $e^*$ (H2), and the realization interval of
$D_j$ is symmetric about $\rho_j/2$; so the constraint tight at its upper end is the reversal image of the one tight at its lower
end, and $\mathrm{hi}_j = \rho_j - \mathrm{lo}_j$ as analytic functions, where $\mathrm{lo}_j, \mathrm{hi}_j$ are the zeros of these
constraints. The same holds at the two ends of the leg: if $g \ne N - 1$, the upper end $s = 1$ of the top shape is the image of
the $A$-graze $t_\ell = -1$, the constraint tight at its lower end (by (H2) the only one), so $\mathrm{hi}_{N-1} = 1 = \rho_{N-1} - \mathrm{lo}_{N-1}$; if $g
\ne 0$, the lower end $s = 0$ of the bottom shape is the zero of $p_0 = s$, whose image is tight at $\mathrm{hi}_0 = \rho_0$. At a
junction two adjacent shapes share their first $\nu - 1$ steps and either take adjacent steps at hit $\nu$,
whose common end is one vertex of $\mathcal P$, or both have $p_{\nu-1} = 0$ (H3); either way the junction is the zero of one and the
same function, $\mathrm{hi}_{j-1} = \mathrm{lo}_j$. Telescoping down from $\mathrm{hi}_{N-1} = 1$ and up from $\mathrm{lo}_0 =
0$,
\[ \mathrm{hi}_g = \sum_{j > g}(-1)^{j-g-1}\rho_j + (-1)^{N-1-g}, \qquad \mathrm{lo}_g = \sum_{j < g}(-1)^{g-1-j}\rho_j, \]
where now $\mathrm{lo}_g = s_X$ and $\mathrm{hi}_g = s_{Y'} = \rho_g - s_Y$ by hypothesis (we take $X$ at the lower end; the other case
is the same with the roles of the ends exchanged). Hence $s_Y - s_X = \rho_g - \mathrm{hi}_g - \mathrm{lo}_g = (-1)^{N-1-g}T$, since
the coefficient of $\rho_j$ in $\rho_g - \mathrm{hi}_g - \mathrm{lo}_g$ is $(-1)^{j-g}$ and the constant is $-(-1)^{N-1-g}$. The zero
set of $\gamma = s_X - s_Y$ near $(e^*, 0)$ is the gluing curve (H4).
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_tiling.pdf}
\caption{Lemma~\ref{lem:tiling} at the (ST) point $\vartheta^* = \frac14$, $G^* = \frac7{16}$ (Example~\ref{ex:ST}), in the limit
$\alpha \to 0$. Each cell is symmetric about half its reversal centre (vertical ticks; the arcs join the two ends of a cell).
Top, $e = e^*$: telescoping down from $s = 1$, the cells tile the leg and reach the end $s = 0$ of the gluing cell $D_0$. Bottom,
$e = e^* + 0.004$: $D_0$, drawn as its own symmetric interval $[0, \rho_0]$, and the cells forced down from the top overlap by
$|T|$ (hatched).}
\label{fig:tiling}
\end{figure}

If the same member were met at both ends, the same computation would give $T \equiv 0$; the hypothesis is what makes $T$ the
gap (Figure~\ref{fig:tiling}). Combining the two lemmas, $T = -2\cot\alpha\operatorname{Im}V - 1$ with
\begin{equation}\label{eq:Valt}
V(w, z) := \sum_{j=0}^{N-1}(-1)^{N-1-j}P_j(w, z),
\end{equation}
the alternating sum of the exponential sums of the cells, top cell with sign $+$.

\emph{Ladders.} The \emph{ladder} $L_t$, $t \ge 1$, is the step sequence with every $\delta = 0$ that climbs to level $t$ and falls
back: its hits have $k_2 = 0$ and levels $\min(\nu, 2t - \nu)$, $1 \le \nu \le 2t$. So by Definition~\ref{def:pair}, with
$\varpi_\lambda(w) := (-1)^\lambda w^{(-1)^{\lambda+1}\lambda}$,
\begin{equation}\label{eq:ladder}
P(L_t) = 1 + 2\sum_{\lambda < t}\varpi_\lambda(w) + \varpi_t(w),
\end{equation}
as hits $\nu$ and $2t - \nu$ have the same level and parity. Ladders are the cells at the corners (Remark~\ref{rem:F}) and the
rungs and top cell at every scale $K \ge 0$ (Section~\ref{sec:K}).

\begin{remark}[The corners: Theorem~A(F)]\label{rem:F}
Lemma~\ref{lem:tiling} needs no word. At the corner $G^*_J = 1/(2J(J+1))$, which is not in the class \eqref{eq:rule}, the leg of
$T_G$ has the $J$ cells $(b^*_{\lambda-1}, b^*_\lambda)$, $b^*_\lambda = \lambda(\lambda + 1)/(J(J+1))$ \cite[Prop.~3.3]{TGIII};
the point is non-degenerate, the gluing cell is the top one, and its ends carry the member $p_{J-1} = 0$ and the image $s = 1$ of
the $A$-graze $t_{2J} = -1$ \cite[Cor.~4.10 and its proof]{FPC}, so the lemma applies. Every step of cell $\lambda$ has $\delta =
0$: it is the ladder $L_\lambda$, and these are the step sequences of the fans of (F) in every panel \cite[Thm.~A]{FPA}. Since $P(L_\lambda) - P(L_{\lambda-1}) = \varpi_\lambda + \varpi_{\lambda-1}$,
pairing the cells from the top gives
\[ V_J = \sum_{\lambda=1}^J(-1)^{J-\lambda}P(L_\lambda) = [J \text{ odd}] + \sum_{\lambda=1}^J\varpi_\lambda(w), \]
so $\operatorname{Im}V_J(e^{i\varepsilon}) = -\sum_{\lambda=1}^J\sin\lambda\varepsilon$ and $T = 2\cot\alpha\sum_{\lambda \le J}\sin\lambda\varepsilon - 1$, with no $z$: the gluing equation $b_J = 1$ of \cite[\S4.1]{FPA}.
With $\cos(\varepsilon/2) = \sin m\alpha$, $\sin(\varepsilon/2) = \cos m\alpha$, $\cos((2J+1)\varepsilon/2) =
(-1)^J\sin((2J+1)m\alpha)$ and $2\sin(J\varepsilon/2)\sin((J+1)\varepsilon/2) = \cos(\varepsilon/2) - \cos((2J+1)\varepsilon/2)$,
for every $\alpha$ and $m$
\[ (-1)^J\cos\alpha\,\sin\bigl((2J+1)m\alpha\bigr) - \sin\bigl((m-1)\alpha\bigr) = -\sin\alpha\,\sin(\varepsilon/2)\cdot T , \]
and $\sin\alpha\sin(\varepsilon/2) \ne 0$ in the window of Theorem~A(F), so there the roots of \eqref{eq:F} are exactly the zeros of
the tiling form.
\end{remark}

\begin{corollary}\label{cor:tilingclass}
At every point of the class \eqref{eq:rule} the gluing curve is the zero set of $T = -2\cot\alpha\operatorname{Im}V(e^{i\varepsilon},
e^{2i\alpha}) - 1$, and for large $m$ the angle $\alpha(m)$ of \cite[Thm.~4.4]{FPC} is the root near $\pi/(2(m + G^*))$ of
$T(\pi - 2m\alpha, \alpha) = 0$.
\end{corollary}

\begin{proof}
Every class point is non-degenerate \cite[Thm.~5.2]{FPC}, and the hypothesis of Lemma~\ref{lem:tiling} is
\cite[Lemma~5.1(2)--(3)]{FPC}: the lower end of the gluing cell lies on the
$O$-member $p_{K+1} = 0$ (at $K = -1$ this is the end $s = 0$ of the leg, $p_0 = s$), and at its upper end the first cut met is
$t_{\ell - \nu_0}$, the reversal image of the $A$-member $t_{\nu_0}$. The angle of \cite[Thm.~4.4]{FPC} solves $\alpha = \pi/(2m
+ e(\alpha^2))$ on the gluing curve, and for large $m$ this equation has exactly one small solution, since $e$ is analytic near
$0$ and $\alpha \mapsto \pi/(2m + e(\alpha^2))$ is then a contraction of $[0, 2/m]$ into itself.
\end{proof}

Here and below, \emph{the root near $\pi/(2(m + G^*))$} means this solution: the point of the branch of the gluing curve
through $(e^*, 0)$ at which $e = \varepsilon/\alpha$ and $\alpha = \pi/(2m + e)$, for $m$ beyond the threshold of \cite[Thm.~4.4]{FPC}.
For large $m$ it is the only root of the trigonometric polynomial in the panel $e = 2G \in [0, 2)$: the expansion of $T(e\alpha,
\alpha)$ in the proof of Corollary~\ref{cor:e2} is analytic in $(e, \alpha^2)$ near $[0, 2] \times \{0\}$, and along the panel,
$\alpha = \pi/(2m + e)$, its derivative in $e$ is $-2\sum v_{kl}k + O(\alpha^2) = \pm q/2 + O(\alpha^2)$ uniformly, so $T$ is
strictly monotone there. For small $m$ there can be other roots, which the tiling form does not select (Remark~\ref{rem:scope}).
The threshold and a window are effective point by point: \cite[Prop.~4.5]{FPC} gives $M_{\mathrm{eff}}(G^*)$, a finite computation
in rational arithmetic from the cells, and for $m \ge M_{\mathrm{eff}}$ an angle $\alpha = \pi/(2m + e)$ with $n(\alpha) < \infty$
and the cells of $G^*$ as fans, with $|e - e^* - e_2\alpha^2| \le \mathsf E\alpha^4$, an explicit $\mathsf E$ and $e_2$ read off
the word (Corollary~\ref{cor:e2}); it is a root of the polynomial, so it is the root near $\pi/(2(m + G^*))$ whenever that is
the only root in the panel, in particular for large $m$. No
threshold is uniform on the class (Remark~\ref{rem:scope}).

At $K = -1$ every hit of a cell has $k_1 \in \{0, 1\}$ \cite[Lemma~5.1(1)]{FPC}, so $V = V_0(z) + wV_1(z)$; Theorem~1 is the
statement that this pair is the word \eqref{eq:word}.

\section{The lowest scale}\label{sec:one}

Throughout this section $\frac14 < G < \frac12$, $\vartheta = 2 - 4G \in (0, 1)$, and $\theta_G := 1/(2G) - 1 = \vartheta/(2 -
\vartheta)$.

\emph{The limit map} \cite[Def.~2.1 and Def.~2.3]{TGI}. $T_G(\mu, y) := (\mu', y - 2\mu'G - 2n)$ with $\mu' := \mu + \sgn y$
($\sgn 0 := -1$) and $n := \lfloor y - \mu'G + \frac12\rfloor$, the \emph{integer} of the step; $\mu$ is the \emph{level}, and a
point $(\mu, y)$ is a \emph{state}. A \emph{launch} is $(0, s/2)$, $s \in (0, 1)$; the \emph{fold} is the set of states with
$T_G(\mu, y) = (-\mu - \sgn y, y)$, and an orbit from the leg that reaches it retraces itself \cite[Lemma~2.2]{TGI}. A \emph{cell} is a maximal interval
of launches that reach the fold with the same itinerary $(\sgn y_\nu, n_\nu)$, and $G$ is a \emph{finite point} if finitely many
cells cover $(0, 1)$ up to finitely many launches. A launch \emph{climbs} if its orbit leaves the levels $|\mu| \le 1$, and a cell
\emph{stays at scale $K$} if $|\mu_\nu| \le K + 2$ along it. For $G' < \frac12$ a state $(0, y)$ has \emph{height} $h \in \Z$ and
\emph{phase} $x \in [0, 1)$, $y + \frac12 - G' = h + x$; two steps of $T_{G'}$, up to level $1$ and back, act as $F$: $x \mapsto x -
2G' \pmod 1$, changing $h$ by $+1$, $-1$, $0$ on $[0, G')$, $[G', 2G')$, $[2G', 1)$ \cite[\S3.2]{TGII}. The dictionary with the
beams: hit $\nu$ in panel $m$ is step $\nu$ of $T_G$, with $k_{1,\nu} = (-1)^{\nu+1}\mu_\nu$ and $k_{2,\nu+1} = (-1)^\nu2n_\nu$
\cite[Lemma~2.5]{TGI}.

\emph{The walk} \cite[\S2]{AK26}. For $\theta \in (0, 1)$ and a start $u_0 \in (\frac12, 1]$ let $u_i := u_0 + i\theta \bmod 1$,
$S_0 := 0$, $S_{i+1} := S_i + \sigma(u_i)$ with $\sigma = +1$ on $(\frac12, 1]$ and $-1$ on $(0, \frac12]$, and let $\tau$ be the first
$n \ge 1$ with $S_n = 0$. Put $I_-(\theta) := (\frac12 - \theta, \frac12] \bmod 1$ and $I_+(\theta) := (1 - \theta, 1]$. For a start
with $\tau < \infty$, off the countably many starts that meet a cut, define the \emph{statistics}
\[ U := \sum_{\substack{i < \tau \\ u_i > \frac12}} z^{S_i}, \quad D := \sum_{\substack{i < \tau \\ u_i \le \frac12}} z^{S_i},
\quad E^\pm := \sum_{\substack{i < \tau - 1 \\ u_i \in I_\pm}} z^{S_{i+1}}, \]
\[ H := \sum_{1 \le i < \tau} z^{S_i}, \qquad \kappa := E^- + 1 . \]

\begin{lemma}\label{lem:Dz}
$D = zU$ and $H = (1 + z)U - 1$.
\end{lemma}

\begin{proof}
$0 = z^{S_\tau} - z^{S_0} = \sum_{i<\tau}z^{S_i}(z^{\sigma(u_i)} - 1) = (z - 1)U + (z^{-1} - 1)D$, and $H = U + D - 1$.
\end{proof}

The following facts are used from inside the proofs of companion lemmas; we state them here.

\begin{lemma}[Recalled facts]\label{lem:facts}
\begin{enumerate}
\item[(i)] \cite[Lemma~3.1(i)]{TGII} Let $G' < \frac12$, and let a state of $T_{G'}$ on level $0$ have height $h \ge 0$, phase
$x$ and $y > 0$. Its step up uses the integer $n = h$ and reaches $(1, y_1)$, $y_1 = x - h - \frac12 - G'$; if $y_1 < 0$
\textup{(}automatic if $h \ge 1$\textup{)}, the following step down uses $n = -h$ if $x \ge G'$ and $n = -h - 1$ if $x < G'$.
If $h \ge 1$, the state reached on level $1$ neither climbs nor lies on the fold.
\item[(ii)] \cite[Lemma~2.1(R2)]{AK26} Let $0 < \theta < \frac12$, $\theta' := \theta/(1 - 2\theta)$ and $C := (0, \frac12 -
\theta] \cup (\frac12, 1 - \theta]$, and let $u_0 \in (\frac12, 1 - \theta]$ have $\tau < \infty$. The visits of the walk to $C$,
read through the collapse $\pi$ that fixes $(0, \frac12 - \theta]$, translates $(\frac12, 1 - \theta]$ by $-\theta$ and rescales
by $1/(1 - 2\theta)$, are the walk at $\theta'$ from $\pi(u_0)$, the \emph{collapsed walk} $S'$ \textup{(}$S'_n$ is its height after the visits to $C$ before time $n$\textup{)}; at the visits to $C$, $S_n = S'_n +
\mathbf 1[u_n \le \frac12]$; and the walk returns to $0$ exactly one step after the collapsed walk \textup{(}\cite[Fig.~1]{AK26} shows the collapse\textup{)}.
\item[(iii)] \cite[Lemma~2.1(D)]{AK26} The map $\jmath(u) = \frac32 - u$ carries the walk at $\theta$ from $u_0$ to the walk at $1 -
\theta$ from $\jmath(u_0)$, with the same increments and heights, off a countable set of starts.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The step up from $(0, y)$ uses the point $h + G'$ of $G' + \Z$, so $y_1 = x - h - \frac12 - G'$; the step down uses the integer
nearest to $y_1$, which is $-h$ or $-h - 1$ according as $x \ge G'$ or $x < G'$, since $y_1 + h \in [-\frac12 - G', \frac12 - G')$
\cite[proof of Lemma~3.1(i)]{TGII}. The last sentence is the statement of \cite[Lemma~3.1(i)]{TGII}: the state climbs, or lies on
the fold, only if $h = 0$. (ii) Removing the arcs $I_-(\theta)$ and $I_+(\theta)$, each of length $\theta$, leaves the rotation by
$\theta$ on a circle of length $1 - 2\theta$, on which $\sigma$ is $-1$ and $+1$ on the two halves of $C$; the orbit passes from
$(\frac12, 1]$ to $(0, \frac12]$ only through $I_+$ and back only through $I_-$, which gives the correction
$\mathbf 1[u_n \le \frac12]$; and after the collapsed walk returns by a step $-1$, the next point lies in $(0, \frac12]$ at height
$1$ and the step after it is $-1$ \cite[proof of Lemma~2.1(R2)]{AK26}. (iii) $\jmath$ conjugates $u \mapsto u + \theta$ to $u
\mapsto u - \theta$ and preserves $\sigma$ off $\{\frac12, 1\}$ \cite[proof of Lemma~2.1(D)]{AK26}.
\end{proof}

\begin{lemma}[A cell's pair is a walk statistic]\label{lem:pairwalk}
Let $s \in (0, 1 - \vartheta)$ be a launch of $T_G$ that closes without climbing, $x_0 := (s + 1 - 2G)/2$ and $u_0 := \frac12 +
x_0/(2G)$. With the statistics of the walk at $\theta_G$ from $u_0$, the pair of its step sequence is
\[ P = (zU + D + E^- + 1,\ -U - D - E^- - 1) = U\ez + \kappa u . \]
A launch $s \in (1 - \vartheta, 1)$ has pair $u$.
\end{lemma}

\begin{proof}
For $s > 1 - \vartheta$ the phase $x_0 \ge G$ and $s < 4G$, so the launch folds at once and closes at hit $2$
\cite[Lemma~3.1(iv)]{TGII}, \cite[Lemma~2.5]{TGI}; hit $1$ is on level $1$ with $k_2 = 0$ and hit $2$ closes, so $P = (1, -1)$.

Let $s \in (0, 1 - \vartheta)$. Then $x_0 \in (\frac12 - G, G)$, and by \cite[Lemma~3.1(iv)]{TGII} the $T_G$-orbit of the
launch is the $F$-orbit of \cite[Lemma~3.1(iii)]{TGII} from height $0$ and phase $x_0$ up to the landing, each step of $F$ being
two steps of $T_G$, up to level $1$ and back. By the dictionary \cite[Lemma~2.5]{TGI}, $k_{1,\nu} = (-1)^{\nu+1}\mu_\nu$ and
$k_{2,\nu+1} = (-1)^\nu 2n_\nu$, where $n_\nu$ is the integer of the step of $T_G$ from state $\nu$; by
Lemma~\ref{lem:facts}(i) the step up from height $h$ uses $n = h$ and the step down $n = -h$ if $x \ge G$, $n = -h - 1$ if $x <
G$. So the $j$-th step of $F$, from height $h$ and phase $x$, makes hits $2j + 1$ (level $1$, $k_1 = 1$, $k_2/2 = h$) and $2j + 2$
(level $0$, $k_1 = 0$, $k_2/2 = h + \mathbf 1[x < G]$): it adds $-z^h$ to $P_1$ and $z^{h + \mathbf 1[x < G]}$ to $P_0$. The
landing state has height $0$; it steps onto the fold (hit $2N_F + 1$, $k_1 = 1$, $k_2 = 0$, with $N_F$ steps of $F$) and the orbit closes at hit $2N_F + 2$,
adding $u$.

By \cite[Lemma~3.1(ii)--(iii)]{TGII} the steps of $F$ are: one from each visit $i < \tau$, at height $S_i$, with $x < G$ if and only
if $u_i > \frac12$; and after each visit $i < \tau - 1$, at height $S_{i+1}$ and phase $x \ge 2G$, $\lfloor \omega_i + \theta_G
\rfloor \in \{0, 1\}$ drift steps, where $\omega_i \equiv u_i - \frac12$, so one drift step exactly when $u_i \in I_-(\theta_G)$.
Summing, $P_0 = zU + D + E^- + 1$ and $P_1 = -U - D - E^- - 1$; with $D = zU$ (Lemma~\ref{lem:Dz}) this is $U\ez + \kappa u$.
\end{proof}

\begin{lemma}[One Ralston step]\label{lem:ralstonstat}
Let $0 < \theta < \frac13$, $\theta' := \theta/(1 - 2\theta)$, and let $u_0 \in (\frac12, 1 - \theta]$ have $\tau < \infty$, with
collapsed start $\pi(u_0) = (u_0 - \theta)/(1 - 2\theta)$ at $\theta'$. Then, with primes for the statistics of the collapsed
walk,
\[ U = zU' + \kappa', \qquad \kappa = \kappa', \qquad E^+ = z(U - U'). \]
A start $u_0 \in (1 - \theta, 1]$ \textup{(}the rung\textup{)} has $(U, \kappa, E^+) = (1, 1, z)$, the same formula at $(U',
\kappa') = (0, 1)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:facts}(ii), the visits to $C := (0, \frac12 - \theta] \cup (\frac12, 1 - \theta]$ form the
collapsed walk at $\theta'$ from $\pi(u_0)$, with $S_n = S'_n + \mathbf 1[u_n \le \frac12]$ at the $C$-visits, and the walk
returns one step after the collapsed walk. Since $\theta < \frac13$, the points between two consecutive $C$-visits are one of:
none; an $I_+$-point (after an upper $C$-visit, followed by a lower one); $I_+, I_-$ (after an upper, followed by an upper; only
if $\theta > \frac14$); an $I_-$-point (after a lower, followed by an upper); $I_-, I_+$ (after a lower, followed by a lower; only if
$\theta > \frac14$). The drift arc of the collapsed walk pulls back as follows: in collapsed coordinates $I_-(\theta') = (\frac12
- \theta', \frac12] \bmod 1$; its part in $(0, \frac12]$ is $C \cap (\frac12 - 2\theta, \frac12 - \theta]$, the lower $C$-points
followed by an $I_-$-point, and its part in $(\frac12, 1]$, non-empty if and only if $\theta > \frac14$, is $(\frac32 - 3\theta, 1 -
\theta]$, the upper $C$-points followed by $I_+, I_-$. So a collapsed visit drifts if and only if its gap contains an
$I_-$-point. Now count. A lower $C$-visit sits one level above its collapsed height; an $I_-$-visit other than the final one
sits at $S' + 1$, where $S'$ is the collapsed height after the $C$-visit of its gap, i.e.\ at $z$ times that visit's drift
weight; the final visit is at height $1$. So $D = zD' + zE^{-\prime} + z$. An original drift is an $I_-$-visit, of weight
$z^{S-1}$, the collapsed drift weight, and $C$- and $I_+$-points never drift; so $E^- = E^{-\prime}$. Upper $C$-visits keep their
height, so $U - U' = \sum_{I_+} z^S$, and $I_+$-visits are up-steps, never last, so $E^+ = z(U - U')$. With $D = zU$ and $D' =
zU'$ (Lemma~\ref{lem:Dz}) the first identity is $U = zU' + \kappa'$. For the rung, $u_1 = u_0 + \theta - 1 \in (0, \theta]$, so
$\tau = 2$, $U = 1$, $E^- = 0$ and $E^+ = z$.
\end{proof}

\begin{lemma}[The flip]\label{lem:flipstat}
Under the map $\jmath$ of Lemma~\ref{lem:facts}\textup{(}iii\textup{)}, which carries the walk at $\theta$ from $u_0$ to the walk at $1 - \theta$ from $\jmath(u_0)$,
\[ U \mapsto U, \qquad E^- \mapsto H - E^+, \qquad E^+ \mapsto H - E^- ; \]
in particular $\kappa \mapsto (1 + z)U - E^+$.
\end{lemma}

\begin{proof}
The first statement is Lemma~\ref{lem:facts}(iii). For $\theta < \frac12$, $I_-(1 - \theta) = (\frac12 + \theta, 1]
\cup (0, \frac12]$, and $\jmath$ maps $I_+(\theta)$ onto $[\frac12, \frac12 + \theta)$; so off the cuts $\jmath(u) \in I_-(1 -
\theta)$ if and only if $u \notin I_+(\theta)$, and likewise $\jmath(u) \in I_+(1 - \theta)$ if and only if $u \notin I_-(\theta)$.
The case $\theta > \frac12$ is the same statement read backwards. Summing $z^{S_{i+1}}$ over $i < \tau - 1$ gives $H - E^\pm$, and
$H = (1 + z)U - 1$ (Lemma~\ref{lem:Dz}).
\end{proof}

\begin{proposition}[One odd digit]\label{prop:odd}
Let $\vartheta < \frac12$, $\vartheta_1 := \vartheta/(1 - \vartheta)$ and $G_1 := \frac12 - \vartheta_1/4$. For a launch $s \in (0, 1 -
\vartheta)$ of $T_G$ that closes without climbing, the launch $s_1 := s/(1 - \vartheta)$ of $T_{G_1}$ closes without climbing, and
their pairs satisfy $P_G(s) = B\,P_{G_1}(s_1)$.
\end{proposition}

\begin{proof}
Here $\theta_G < \frac13$ and $\theta_{G_1} = \vartheta/(2 - 3\vartheta) = \theta_G/(1 - 2\theta_G)$. By \cite[Lemmas~A.2 and
A.3(a)]{TGIII} the launch $s$ follows the walk at $\theta_G$ from its start $u_0$ and $s_1$ the walk at $\theta_{G_1}$ from
$\pi(u_0)$, both close without climbing (labels are carried by \cite[Lemma~A.1]{TGIII}), and $s_1$ lies in the top rung $(1 -
\vartheta_1, 1)$ of $G_1$ if and only if $u_0 \in I_+(\theta_G)$. By Lemmas~\ref{lem:pairwalk} and~\ref{lem:ralstonstat},
\[ P_G(s) = (zU' + \kappa')\ez + \kappa'u = U'(z\ez) + \kappa'(\ez + u) = B(U'\ez + \kappa'u) = BP_{G_1}(s_1), \]
with $(U', \kappa') = (0, 1)$, $P_{G_1}(s_1) = u$, in the rung case.
\end{proof}

\begin{proposition}[One block]\label{prop:block}
Let $\vartheta = [0; 1, 4m + \vartheta'']$ with $m \ge 0$ and $0 < \vartheta'' \le 1$ \textup{(}$\vartheta'' = 1$ if $m = 0$\textup{)}, $\zeta := 1 - \vartheta$, and, if $\vartheta'' <
1$, $G'' := \frac12 - \vartheta''/4$. For a launch $s = \zeta s'' \in (0, \zeta)$ of $T_G$ that closes without climbing,
\[ P_G(s) = BZ^m\,P_{G''}(s''), \]
where for $\vartheta'' = 1$ the right side is read as $BZ^mu$.
\end{proposition}

\begin{proof}
Let $m \ge 1$. By \cite[Lemmas~A.2 and A.3]{TGIII}, composed as in the proof of \cite[Prop.~4.1]{TGIII}, the launch runs through
Ralston's chain: the walk at
$\theta_G = (4m + \vartheta'')/(4m + \vartheta'' + 2)$; the flip to $\tilde\theta_0 := 1 - \theta_G = 2/(4m + 2 + \vartheta'')$;
$m$ Ralston steps $\tilde\theta_k \mapsto \tilde\theta_{k+1}$, $\tilde\theta_k = 2/(4(m - k) + 2 + \vartheta'') < \frac13$, whose
starts avoid the rung \cite[Lemma~A.3(c)]{TGIII}; the flip at $\tilde\theta_m = 2/(2 + \vartheta'')$ to $\Theta := \vartheta''/(2 +
\vartheta'') < \frac13$; and one Ralston step from $\Theta$ to $\Theta/(1 - 2\Theta) = \theta_{G''}$, landing in the top rung of
$G''$ exactly when $s''$ does \cite[Lemma~A.3(a), (b), (d)]{TGIII}. Let $(U'', \kappa'')$ be the statistics of $s''$, so
$P_{G''}(s'') = U''\ez + \kappa''u =: V''$. We follow the statistics back up the chain.

At $\Theta$, by Lemma~\ref{lem:ralstonstat}: $U_y = zU'' + \kappa''$ and $E^+_y = z(U_y - U'')$. The flip to $\tilde\theta_m$
(Lemma~\ref{lem:flipstat}) keeps $U_y$ and gives $\kappa_m = (1 + z)U_y - E^+_y = U_y + zU'' = 2zU'' + \kappa'' = V''_0$. The $m$
Ralston steps keep $\kappa = V''_0$ and give $U_0 = z^mU_y + V''_0[m]_z$; at the first of them $E^+ = z(U_0 - U_1) = (z - 1)U_0 +
V''_0$, since $zU_1 = U_0 - V''_0$. The flip back to $\theta_G$ keeps $U_0$ and gives $\kappa_G = (1 + z)U_0 - E^+ = 2U_0 - V''_0$.
By Lemma~\ref{lem:pairwalk}, $P_G(s) = U_0\ez + (2U_0 - V''_0)u$. Since $B^{-1}\ez = \ez/z$ and $B^{-1}u = u - \ez/z$,
\[ B^{-1}P_G(s) = (2U_0 - V''_0)u + \frac{V''_0 - U_0}{z}\ez, \]
whose first coordinate is $V''_0$ and whose second is $((1 - z)U_0 - V''_0)/z$. Inserting $U_0$ and then $U_y$, $(1 - z)U_0 -
V''_0 = z^m((1 - z)U_y - V''_0) = -z^{m+1}((1 + z)U'' + \kappa'') = z^{m+1}V''_1$. So $B^{-1}P_G(s) = Z^mV''$.

If $\vartheta'' = 1$ there is no $G''$: the window at $\Theta = \frac13$ is a single rung, whose statistics are $(U_y, E^+_y) =
(1, z)$ (Lemma~\ref{lem:ralstonstat}), the values of the formulas above at $(U'', \kappa'') = (0, 1)$, so the same computation
gives $BZ^mu$. If $m = 0$, then $\vartheta'' = 1$ by hypothesis, so $\vartheta = [0; 1, 1] = \frac12$ and
$\theta_G = \frac13$; every launch $s \in (0, \frac12)$ has start $u_0 = 2(1 + s)/3$ in the rung, so $(U, \kappa) = (1, 1)$ and
$P_G = \ez + u = Bu$.
\end{proof}

\begin{remark}[Why $Z$]\label{rem:whyZ}
In the coordinates $(U, \kappa, E^+)$ of the statistics, Lemma~\ref{lem:ralstonstat} is the linear map
\[ R = \begin{pmatrix} z & 1 & 0 \\ 0 & 1 & 0 \\ z(z - 1) & z & 0 \end{pmatrix} \]
applied to the collapsed statistics (it ignores $E^{+\prime}$), and Lemma~\ref{lem:flipstat} is the involution
\[ J = \begin{pmatrix} 1 & 0 & 0 \\ 1 + z & 0 & -1 \\ 1 + z & -1 & 0 \end{pmatrix}, \]
since $H - E^- = (1 + z)U - \kappa$. A direct multiplication gives $JRJ\cdot R = R\cdot Z$, where $Z$ acts on $(U', \kappa')$ by
its matrix $\bigl(\begin{smallmatrix} -z & -1 \\ 2z(1 + z) & 2z + 1 \end{smallmatrix}\bigr)$ in the basis $(\ez, u)$. So the chain in the proof of
Proposition~\ref{prop:block} is $JR^mJR = (JRJ)^mR = RZ^m$: the two flips conjugate the Ralston step into $Z$ on the image of $R$,
and the block's pair is $BZ^m$ because the pair of $R(X)$ is $BX$ (Proposition~\ref{prop:odd}). The identity is a computation; we
know no reason for it from the walk. Its effect on the equation is that $Z$ acts on $w$ as the panel shift $w \mapsto zw$
(Remark~\ref{rem:group}). Figure~\ref{fig:block} shows the chain.
\end{remark}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth, box/.style={draw, rounded corners=2pt, inner sep=3pt, font=\small}, lab/.style={font=\footnotesize}]
\node[box] (a0) at (0, 1.5) {$\theta_G$};
\node[box] (a1) at (3.2, 1.5) {$\theta_{G_1} = \theta_G/(1 - 2\theta_G)$};
\draw[->] (a0) -- node[above, lab] {$R$} (a1);
\node[lab, anchor=west] at (5.4, 1.5) {one odd digit: $P_G = B\,P_{G_1}$};
\node[box] (b0) at (0, 0) {$\theta_G$};
\node[box] (b1) at (2.1, 0) {$1 - \theta_G$};
\node[box] (b2) at (4.6, 0) {$\tilde\theta_m$};
\node[box] (b3) at (6.5, 0) {$\Theta$};
\node[box] (b4) at (8.6, 0) {$\theta_{G''}$};
\draw[->] (b0) -- node[above, lab] {$J$} (b1);
\draw[->] (b1) -- node[above, lab] {$R^m$} (b2);
\draw[->] (b2) -- node[above, lab] {$J$} (b3);
\draw[->] (b3) -- node[above, lab] {$R$} (b4);
\node[lab] at (4.3, -0.75) {one block $4m$: \ $JR^mJR = RZ^m$, \ so $P_G = BZ^m\,P_{G''}$};
\end{tikzpicture}
\caption{The chain of rotations behind Propositions~\ref{prop:odd} and~\ref{prop:block}, read left to right; the label on each
arrow is the map that expresses the statistics $(U, \kappa, E^+)$ at its tail through those at its head (Lemma~\ref{lem:ralstonstat}:
$R$; Lemma~\ref{lem:flipstat}: $J$). The pair of $R(X)$ is $BX$, and the two flips turn the $m$ Ralston steps of a block into
$Z^m$ (Remark~\ref{rem:whyZ}).}
\label{fig:block}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_copy.pdf}
\caption{The proof of Theorem~1 at $\vartheta^* = [0; 1, 4, 2, 1] = \frac{13}{16}$ ($c_1 = 1$, $m_1 = 1$), in the limit $\alpha \to 0$.
The leg of $G^*$ is $c_1$ rungs, here one with pair $u$, above the image under $s = \zeta s''$ of the leg of $G''$, $\vartheta'' =
\frac13$, cell by cell; each copied cell has the pair of its preimage multiplied by $B^{c_1}Z^{m_1}$. With the signs of the
alternating sum, $V(\vartheta^*) = u - BZ\,V(\vartheta'') = f(Z\,V(\vartheta''))$. The cells and pairs are computed, not drawn by
hand (Appendix~\ref{app:computer}).}
\label{fig:copy}
\end{figure}

\begin{proof}[Proof of Theorem~1]
Write $\vartheta^* = [0; c_1, 4m_1 + \vartheta'']$, where $\vartheta'' = [0; c_3, c_4, \dots]$ if $n \ge 2$ and $\vartheta'' = 1$
\textup{(}the last digit $4m_1 + 1$\textup{)} if $n = 1$. By \cite[Prop.~4.1]{TGIII} \textup{(}its part (R): the intervals $(1 - (i+1)\vartheta^*, 1 - i\vartheta^*)$, $0 \le i < c_1$, are
cells; for $n \ge 2$ its part (S): $s'' \mapsto \zeta s''$, $\zeta = 1 - c_1\vartheta^*$, maps the cells of $G''$ that do not climb onto those of
$G^*$ in $(0, \zeta)$; for $n = 1$ its part (T) with $c_2 \equiv 1 \pmod 4$: $(0, \zeta)$ is one cell\textup{)}, the leg of $T_{G^*}$ consists of $c_1$ rungs filling $[\zeta, 1)$, rung $i$ (from the top, $0 \le i < c_1$) being the cell $(1 - (i+1)\vartheta^*, 1 - i\vartheta^*)$,
and below them the image under $s = \zeta s''$ of the leg of $G''$, cell by cell and in order (Figure~\ref{fig:copy}); at a class point no launch climbs, since every cell stays \cite[Thm.~1]{TGIII}.
Applying Proposition~\ref{prop:odd} $i$ times takes rung $i$ to the top rung of $\frac12 - \vartheta_i/4$, $\vartheta_i =
[0; c_1 - i, \dots]$, whose pair is $u$ (Lemma~\ref{lem:pairwalk}); so rung $i$ has pair $B^iu$. Applying it $c_1 - 1$ times and
then Proposition~\ref{prop:block} gives each copied cell the pair $B^{c_1}Z^{m_1}$ times the pair of the corresponding cell of
$G''$. With $N$ cells, rung $i$ is cell $N - 1 - i$, and \eqref{eq:Valt} becomes
\[ V(\vartheta^*) = \sum_{i < c_1}(-B)^iu + (-B)^{c_1}Z^{m_1}V(\vartheta'') = f^{c_1}\bigl(Z^{m_1}V(\vartheta'')\bigr), \]
since $f^c(X) = \sum_{i<c}(-B)^iu + (-B)^cX$; for $n = 1$ the inner value is $V = u = f(0)$. Induction on $n$ gives
\eqref{eq:word}. Corollary~\ref{cor:tilingclass} gives the gluing curve, and $e^{i\varepsilon} = -z^{-m}$ in panel $m$ gives
\eqref{eq:glue1m}.
\end{proof}

\begin{example}[The shortest word: Theorem~A(ST)]\label{ex:ST}
For $j \ge 2$ the class point $\vartheta^* = [0; j - 1, 1] = 1/j$ has $V = f^{j}(0) = \sum_{i < j}(-B)^iu$, and for every
$\alpha$ and $m$
\begin{multline*} 2\cos\alpha\,\sin(j\alpha)\,\sin\bigl((2m-j+1)\alpha\bigr) + \sin^2\alpha - 2\sin^2(j\alpha) \\ =
(-1)^{j+1}\sin^2\alpha \cdot T(\pi - 2m\alpha, \alpha) . \end{multline*}
So the roots of \eqref{eq:ST} in the window of Theorem~A(ST) are exactly the zeros of the tiling form. That the lifted angle is,
for large $m$, the root of \eqref{eq:ST} is \cite[Cor.~5.3]{FPC}; the word reproduces \eqref{eq:ST} identically in $\alpha$. At $m \ge
2j - 1$ the $j$ fans of (ST) have exactly the step sequences of the $j$ cells of $1/j$ (the fans: \cite[\S4.2]{FPA}; the cells: the proof of Theorem~1), so \eqref{eq:ST} is
the tiling equation of the fans themselves, not only of their limits.

\emph{Derivation.} Here $n = 1$, $c_1 = j - 1$ and $m_1 = 0$, so $V = f^{j-1}(Z^0f(0)) = f^j(0) = \sum_{i<j}
(-B)^iu$ by Theorem~1, and $T = \sum_{i<j}(-1)^iC_i - 1$ with $C_i := -2\cot\alpha\operatorname{Im}[(1, w)\cdot B^iu]$. Since
$B^iu = u + [i]_z\ez$, $(1, w)\cdot u = 1 - w$, $(1, w)\cdot\ez = 2e^{i\alpha}(e^{i\alpha} - w\cos\alpha)$ and $[i]_z = e^{i(i-1)\alpha}
\sin(i\alpha)/\sin\alpha$,
\[ \operatorname{Im}\bigl[(1, w)\cdot B^iu\bigr] = -\sin\varepsilon + \frac{2\sin i\alpha}{\sin\alpha}\bigl(\sin(i + 1)\alpha -
\cos\alpha\,\sin(\varepsilon + i\alpha)\bigr) . \]
With $\varepsilon = \pi - 2m\alpha$ and $2\sin i\alpha\sin(i+1)\alpha = \cos\alpha - \cos(2i + 1)\alpha$, $2\sin i\alpha\sin(2m -
i)\alpha = \cos(2m - 2i)\alpha - \cos 2m\alpha$, the alternating sums over $i < j$ are geometric:
\begin{gather*} \sum_{i<j}(-1)^i\cos(2i + 1)\alpha = \frac{1 - (-1)^j\cos 2j\alpha}{2\cos\alpha}, \\ \sum_{i<j}(-1)^i\cos(2m -
2i)\alpha = \frac{\cos(2m + 1)\alpha - (-1)^j\cos(2m - 2j + 1)\alpha}{2\cos\alpha}, \end{gather*}
and $\sum_{i<j}(-1)^i = \chi := \mathbf 1[j \text{ odd}]$. Inserting these, with $\sin\varepsilon = \sin 2m\alpha$ and $\chi(\cos\alpha\cos 2m\alpha -
\sin\alpha\sin 2m\alpha) = \chi\cos(2m + 1)\alpha$, the sum $S := \sum_{i<j}(-1)^i\operatorname{Im}[(1, w)\cdot B^iu]$ is
\begin{multline*} \sin\alpha\,S = \chi\cos(2m + 1)\alpha + \chi\cos\alpha - \frac{1 - (-1)^j\cos 2j\alpha}{2\cos\alpha} \\ -
\frac{\cos(2m + 1)\alpha - (-1)^j\cos(2m - 2j + 1)\alpha}{2} . \end{multline*}
Since $T = -2\cot\alpha\,S - 1$ and $1 - 2\chi = (-1)^j$,
\[ \sin^2\alpha\,T = (-1)^j\bigl[\cos^2\alpha - \cos 2j\alpha + \cos\alpha\bigl(\cos(2m + 1)\alpha - \cos(2m - 2j + 1)\alpha\bigr)\bigr], \]
and $\cos^2\alpha - \cos 2j\alpha = 2\sin^2 j\alpha - \sin^2\alpha$, $\cos(2m + 1)\alpha - \cos(2m - 2j + 1)\alpha = -2\sin j\alpha\sin(2m - j +
1)\alpha$ give the identity.
\end{example}

\section{Every scale}\label{sec:K}

Fix $K \ge 0$ and $\xi^* = [c; a_1, \dots, a_n]$ in the class \eqref{eq:rule}, $c = c_K$, $\theta_0 := \xi^* - c \in (0, 1)$,
$e^* = 1/\xi^*$, and put $M := (a_1 - 1)/2 + a_3/2 + a_5/2 + \dots + a_n/2$. The ladders $L_t$, $t \ge 1$, and their exponential sums \eqref{eq:ladder} are those of Section~\ref{sec:tiling}. Define the per-cell ladder constant
\[ A_K(w) := (1 - c) + (c - 3)w + 4\sum_{\lambda=2}^{K+1}\varpi_\lambda(w) + 2\varpi_{K+2}(w) . \]

\begin{lemma}[Cells at scale $K$; {\cite[Lemma~3.5]{TGIII} and Steps~1--4 of its proof}]\label{lem:cellsK}
Put $\beta := (K+2)^2G^*$ \textup{(}called $B$ in \cite{TGIII}\textup{)} and $s_K := (K+1)(K+2)e^*$. From the bottom, the cells of
$G^* = 1/(2\xi^*)$ are the rungs $R_j = (j(j+1)e^*, (j+1)(j+2)e^*)$, $0 \le j \le K$, which are the ladders $L_{j+1}$; the $M$
cells in $(s_K, 4\beta - 1)$, which are the images of the cells of the Aaronson--Keane partition $A(\theta_0)$ in its window
$W(\theta_0)$ \cite[\S4]{AK26}, in order, $M$ being the number of these cells \cite[Prop.~5.4]{AK26}; and the top cell $(4\beta - 1, 1)$, the ladder $L_{K+2}$. A cell above $s_K$ consists of the ascent (hits $1,
\dots, 2K + 2$, levels $\min(\nu, 2K + 4 - \nu)$, $\delta = 0$, $k_2 = 0$), the core, the mirror image of the ascent, and the closing hit $\ell$; and hit
$2K + 2 + i$ of the core is hit $i$ of the virtual launch $s' := s + 2e - 4\beta$, in the same state.
\end{lemma}

\begin{theorem}\label{thm:K}
With $\mathcal W$ and $\mathcal T_K$ as in Theorem~2, $V^{(-1)} := f^{(a_1+1)/2}(\mathcal W)$ and $s_A := -\mathbf 1[M \text{ odd}]$, the
alternating sum \eqref{eq:Valt} of the $N = K + M + 2$ cells of $G^* = 1/(2\xi^*)$ is
\[ V(w, z) = \Phi_K\bigl(V^{(-1)} - u\bigr) + s_A A_K(w) + \sum_{j=0}^{K}(-1)^{N-1-j}P(L_{j+1}) + P(L_{K+2}), \]
where $\Phi_K$ is the linear map with $\Phi_K(\ez) = \ez + (c - 1)(1 + z)u$, $\Phi_K(u) = u$, the first term being read as $V_0 + wV_1$.
Moreover $\Phi_K(V^{(-1)} - u) = (Z - \mathcal T_K(B + Z))f^{(a_1-1)/2}(\mathcal W)$.
\end{theorem}

Collecting the terms with $k_1 \in \{0, 1\}$ gives Theorem~2, with $b = s_A(1 - c, c - 3) + \sum_{j \le K}(-1)^{N-1-j}r_j + (1,
-2)$, $r_0 = u$, $r_j = (1, -2)$ for $j \ge 1$, and the remaining $V_k$ are read off \eqref{eq:ladder} and $A_K$.

\begin{proof}
\emph{The cells} are those of Lemma~\ref{lem:cellsK}.

\emph{One cell above $s_K$.} The core is computed as in Lemma~\ref{lem:pairwalk}, from \cite[Lemma~3.1(i)--(iii), (v)]{TGII}, which
hold for every $G' < \frac12$ and for virtual starts, and from Lemma~\ref{lem:facts}(i), by which states at height $\ge 1$ neither
climb nor fold. Three things change: the start is virtual, so its own step is not taken and hit $2K + 3$ is its
first hit; with $1/(2G^*) = c + \theta_0$ there are $c - 1 + \mathbf 1[u_i \in I_-(\theta_0)]$ drift steps after visit $i$
\cite[Lemma~3.1(ii)]{TGII}; and the landing climbs (hit $2K + 3 + 2N_F$, adding $-1$ to $P_1$) instead of folding. Outside the core
the hits with $k_1 \in \{0, 1\}$ are $\nu = 1$ and $\nu = \ell - 1$ ($-1$ each in $P_1$) and $\nu = \ell$ ($+1$ in $P_0$). So, for the
walk at $\theta_0$ from the start of $s'$,
\begin{align*} P_0 &= zU + D + E^- + (c - 1)H + 1, \\ P_1 &= -(U + D + E^- + (c - 1)H) - 3, \end{align*}
that is, $(P_0, P_1) = \Phi_K(U\ez + \kappa u) + (1 - c, c - 3)$
by Lemma~\ref{lem:Dz}. The hits with $|k_1| \ge 2$ lie on the ascent and its mirror: level $\lambda \in [2, K + 1]$ is met at hits
$\lambda$ and $2K + 4 - \lambda$, of the parity of $\lambda$, and again in the mirror, giving $4\varpi_\lambda$; level $K + 2$ once in
each, giving $2\varpi_{K+2}$. So the exponential sum of a cell above $s_K$ is $\Phi_K(U\ez + \kappa u) + A_K(w)$.

\emph{The $M$ cells together.} The point $\tilde G := 1/(2(1 + \theta_0))$ has $\tilde\xi = [1; a_1, \dots, a_n]$, a class point at
$K = -1$, and $\theta_{\tilde G} = \theta_0$. By \cite[Lemma~A.2]{TGIII} its cells below the top rung are the cells of
$A(\theta_0)$ in $W(\theta_0)$, in the same order and with the same starts. So the alternating sum of $U\ez + \kappa u$ over the
$M$ cells, top one with sign $-$, is $V^{(-1)} - u$ by Section~\ref{sec:one} with the top rung removed, and their constants
$A_K$, with alternating signs and the top one negative, add up to $s_AA_K$.

\emph{Assembly.} The rungs and the top cell are ladders, with signs $(-1)^{N-1-j}$ and $+$. Finally $\Phi_K(V^{(-1)} - u) =
\Phi_K(-B f^{(a_1-1)/2}(\mathcal W))$, and $\Phi_K \circ (-B) = Z - \mathcal T_K(B + Z)$, by evaluating both sides on $\ez$ and $u$.
\end{proof}

\begin{proof}[Proof of Theorem~2]
By Corollary~\ref{cor:tilingclass} the gluing curve is the zero set of $T = -2\cot\alpha\operatorname{Im}V - 1$, and
Theorem~\ref{thm:K} computes $V$.
\end{proof}

\section{The second-order coefficient}\label{sec:e2}
In \cite[Thm.~4.4]{FPC} the lift is located through the expansion $e = e^* + e_2\alpha^2 + O(\alpha^4)$, $e = \varepsilon/\alpha$,
of the gluing curve near $(e^*, 0)$, $e^* = 2G^*$; there $e_2$ is a signed sum of cubic polynomials over the itinerary of the gluing
cell \cite[Thm.~5.2]{FPC}. The tiling form gives it as a ratio of moments of the whole word.

\begin{corollary}\label{cor:e2}
Let $G^*$ be a point of the class \eqref{eq:rule}, with denominator $q$, and write the alternating sum of Theorems~1 and~2 as
$V = \sum_{k, l} v_{kl}w^kz^l$. Put $x_{kl} := ke^* + 2l$ and $\Lambda(x) := x(x^2 + 2)/3$. Then
\[ \sum_{k,l} v_{kl}\,x_{kl} = -\frac12, \qquad \sum_{k,l} v_{kl}\,k = (-1)^{N - g}\,\frac q4, \qquad e_2 = \frac{\sum_{k,l}
v_{kl}\,\Lambda(x_{kl})}{2\sum_{k,l} v_{kl}\,k} , \]
with $N$ cells and gluing cell $D_g$ as in Lemma~\ref{lem:tiling}: at $K \ge 0$, $N = K + M + 2$ and $g = K + 1$ \textup{(}Lemma~\ref{lem:cellsK}\textup{)},
so the sign is $(-1)^{M+1}$. At $K = -1$, $q = 4Q$ where $\vartheta^* = P/Q$, $g = 0$ and
$N = 1 + c_1 + c_3 + \dots + c_{2n-1}$, and, for fixed $n$, $q^4e_2$ is a polynomial in the exponents $c_1, m_1, \dots, c_{2n-1},
m_n$ of \eqref{eq:word}.
\end{corollary}

\begin{proof}
For bounded $x$, $\cot\alpha\,\sin(x\alpha) = x - \frac12\Lambda(x)\alpha^2 + O(\alpha^4)$. Since $\operatorname{Im}V(e^{ie\alpha},
e^{2i\alpha}) = \sum v_{kl}\sin((ke + 2l)\alpha)$,
\[ T(e\alpha, \alpha) = -1 - 2\sum_{k,l} v_{kl}(ke + 2l) + \alpha^2\sum_{k,l} v_{kl}\Lambda(ke + 2l) + O(\alpha^4) \]
uniformly for $e$ near $e^*$. By Corollary~\ref{cor:tilingclass} the hypothesis of Lemma~\ref{lem:tiling} holds with the
$O$-member $X$ at the lower end of the gluing cell and the $A$-member $Y$ at the upper, so by its proof $s_Y - s_X =
(-1)^{N-1-g}T$ identically; and $s_Y - s_X$, the launch height of the $A$-member minus that of the $O$-member, is the gluing gap
$\gamma$ of \cite{FPC}, which vanishes at $(e^*, 0)$
with $\partial_e\gamma(e^*, 0) = q/2$ \cite[Lemma~5.1(2)]{FPC}. The constant term at $e^*$ gives the first identity,
$\partial_eT = -2\sum v_{kl}k = (-1)^{N-1-g}q/2$ the second, and the implicit function theorem, $e_2 =
-\partial_{\alpha^2}T/\partial_eT$ at $(e^*, 0)$, the third.

At $K = -1$ the digits $c_2, \dots, c_{2n-2}$ are divisible by $4$ and $c_{2n}$ is odd, so by the continuant recursion the
numerator $P$ of $\vartheta^*$ is $\equiv c_{2n} \equiv 1 \pmod 2$; hence $G^* = (2Q - P)/(4Q)$ is in lowest terms and $q = 4Q$.
By the proof of Theorem~1 the leg has $c_1$ rungs above a copy of the leg of $G''$ (one cell $(0, \zeta)$ if $n = 1$), so $N
= 1 + c_1 + c_3 + \dots + c_{2n-1}$, and $g = 0$. The moments $\sum_l v_{kl}l^j$ of $V$ alternate in the odd-place exponents,
through the linear part $-B$ of $f$; we remove the sign first. Let
\[ X^* := (I + B)^{-1}u = \Bigl(\frac{1 - z}{2(1 + z)},\ 0\Bigr), \]
the fixed point of $f$, also fixed by $Z$. Since $f^c(X) = X^* + (-B)^c(X - X^*)$ and $f(0) - X^* = BX^*$,
\[ V = X^* + (-1)^{N-1}W, \qquad W := B^{c_1}Z^{m_1}B^{c_3}Z^{m_2}\cdots B^{c_{2n-1}}Z^{m_n}BX^* . \]
As $X^*_0(e^{2i\alpha}) = -\frac i2\tan\alpha$, $-2\cot\alpha\operatorname{Im}X^*_0 = 1$, so $T = (-1)^{N-1}\hat T$ with $\hat T :=
-2\cot\alpha\operatorname{Im}[W_0(z) + wW_1(z)]$. The entries of $W$ are rational with poles only at $z = 0, -1$, and the expansion
above holds for $\hat T$, without the constant $-1$, with $\sum_l v_{kl}l^j$ replaced by $\mu_{kj} := (z\,d/dz)^jW_k|_{z = 1}$: it
depends on $V_k$ only through its Taylor coefficients at $z = 1$. So $e_2 = \sum_{k,j}\mu_{kj}\lambda_{kj}/(2\mu_{10})$, where
$\Lambda(ke^* + 2l) = \sum_j\lambda_{kj}l^j$, and $\mu_{10} = (-1)^{N-1}\sum v_{kl}k = -q/4$ by the second identity. With $X_{kl} :=
qx_{kl} = 2k(2Q - P) + 8lQ$ this reads
\[ q^4e_2 = -\frac23\sum_{k \in \{0, 1\}}\Bigl[\bigl(X_{kl}^3 + 2q^2X_{kl}\bigr)\Bigr]_{l^j \mapsto \mu_{kj}} . \]
Since $P$ and $Q$ are continuants, of degree one in each digit, $q$ and the coefficients of $X_{kl}$ as a polynomial in $l$ are
polynomials in the exponents, and it remains that the $\mu_{kj}$, $j \le 3$, are. In the basis $(\ez, u)$, whose vectors have
polynomial coordinates,
\[ B^c = \begin{pmatrix} z^c & [c]_z \\ 0 & 1 \end{pmatrix}, \qquad Z^m = I + [m]_z\begin{pmatrix} -(1 + z) & -1 \\ 2z(1 + z) &
2z \end{pmatrix}, \]
and the values at $z = 1$ of $(z\,d/dz)^j$ applied to $z^c$ and to $[c]_z$ are $c^j$ and $\sum_{r<c}r^j$, polynomials in $c$. The
vector $BX^* = u - X^*$ has the coordinates $(1/(2(1 + z)), \frac12)$ in this basis, analytic at $z = 1$ and independent of the
exponents, so by the Leibniz rule every $\mu_{kj}$ is a polynomial in $c_1, m_1, \dots,
c_{2n-1}, m_n$.
\end{proof}

For $\vartheta^* = \frac56$ (Example~\ref{ex:56}), $\sum v_{kl}k = V_1(1) = 6$ and $e_2 = \frac{1279}{10368}$. On the row $\vartheta^*
= 1/j$ the corollary returns the value $e_2 = (4j^2 - 1)(2j^2 + 1)/(48j^3)$ of \cite[Cor.~5.3]{FPC}.

\begin{corollary}[One block]\label{cor:oneblock}
Let $\vartheta^* = [0; c, 4m_1 + 1] = P/Q$ with $c \ge 1$ and $m_1 \ge 0$, so that $P = 4m_1 + 1$ and $Q = cP + 1$. Then
\[ 96Q^3e_2 = c\bigl[4Q(4Q^2 + 4Q + 7) - P^2(P^2 + 8Q - 3)\bigr] + 18Q . \]
For $c \ge 2$, $e_2 > 0$ if $m_1 < 4c^3 - 2c$ and $e_2 < 0$ if $m_1 > 4c^3 - 2c$, while at $m_1 = 4c^3 - 2c$, $e_2 > 0$ exactly
when $c \le 4$; for $c = 1$, $e_2 > 0$ exactly when $m_1 \le 3$. So along each such row the lifted angles, $G = G^* +
\pi^2e_2/(8m^2) + O(m^{-3})$ in panel $m$ \cite[Thm.~4.4]{FPC}, approach $G^*$ from above for small $m_1$ and from below for large $m_1$.
\end{corollary}

\begin{proof}
Here $n = 1$, $N = c + 1$ and $W = B^cZ^{m_1}BX^*$ (proof of Corollary~\ref{cor:e2}). Put $z = e^t$, so that $z\,d/dz = d/dt$ and
$\mu_{kj}$ is $j!$ times the coefficient of $t^j$ in $W_k(e^t)$. In the basis $(\ez, u)$ the entries of $B^c$ and $Z^{m_1}$ are $1$,
$e^{ct}$, $(e^{ct} - 1)/(e^t - 1)$, $(e^{m_1t} - 1)/(e^t - 1)$ and polynomials in $e^t$, and $BX^* = (1/(2(1 + e^t)), \frac12)$;
expanding to order $t^3$ gives the $\mu_{kj}$, $j \le 3$, as polynomials in $c$ and $m_1$, with $\mu_{10} = -Q$ as the second
identity requires, and inserting them in the formula for $q^4e_2$ of Corollary~\ref{cor:e2}, $q = 4Q$, gives the display after a
symbolic simplification (Appendix~\ref{app:computer}). At $m_1 = 0$ it is the value on the row $1/j$, $j = c + 1$.

For the sign write $d := P$ and $f(d) := 96Q^3e_2$, a polynomial in $d$:
\[ f(d) = -cd^4 + (16c^4 - 8c^2)d^3 + (64c^3 - 5c)d^2 + (108c^2 + 18c)d + 60c + 18 . \]
Its coefficients change sign once, so $f$ has exactly one positive root $d^*$, and $e_2 > 0$ if and only if $P < d^*$. With $b :=
16c^3 - 8c$ the first two terms cancel at $d = b$, so that
\[ f(b + \delta) = -c\delta(b + \delta)^3 + (64c^3 - 5c)(b + \delta)^2 + (108c^2 + 18c)(b + \delta) + 60c + 18 ; \]
hence $f(b) > 0$, and $f(b + \delta)/(b + \delta)^2 = -c\delta(b + \delta) + 64c^3 - 5c + r$ with $0 < r < 5$ for $c \ge 2$. At
$\delta = 5$ this is $-80c^4 + 64c^3 + 40c^2 - 30c + r < 0$, and at $\delta = 1$ it is $c(-16c^3 + 64c^2 + 8c - 6) + r$, positive
for $c \le 4$ and negative for $c \ge 5$. As $P \equiv 1 \pmod 4$ and $b \equiv 0 \pmod 8$, the values of $P$ next to $d^* \in (b, b
+ 5)$ are $b - 3$, $b + 1$, $b + 5$, i.e.\ $m_1 = 4c^3 - 2c - 1$, $4c^3 - 2c$, $4c^3 - 2c + 1$, which gives the claim for $c \ge 2$.
For $c = 1$, $f(13) = 702 > 0 > f(17) = -24946$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[The group]\label{rem:group}
Through the gluing sum $(1, w)\cdot V$, a matrix $\Gamma$ acts on $w$ by the M\"obius map $w \mapsto (\Gamma_{01} + w\Gamma_{11})/(\Gamma_{00} +
w\Gamma_{10})$. Then $Z$ is the rotation $w \mapsto zw$, i.e.\ $\varepsilon \mapsto \varepsilon + 2\alpha$, so $Z^m$ moves the panel by
$m$; $B$ fixes $p := (1 + z)/2 = \cos\alpha\,e^{i\alpha}$ and $1/\bar p$ and is a rotation of the unit disk by $-2\alpha$ about $p$.
The hyperbolic triangle with vertices $0$, $p$, $1$ has angles $(\alpha, \alpha, 0)$. A rotation by twice the angle at a vertex
is the product of the reflections in the two sides through that vertex; so $Z$ and $B^{-1}$ are products of the reflections in the
sides through $0$, resp.\ $p$, with the side $0p$ in common, and, since the action goes through $(1, w)\Gamma$ and so reverses
products, $ZB^{-1}$ is the product of the reflections in the two sides
through the ideal vertex $1$, a parabolic fixing $1$ ($\operatorname{tr} = -2$, $\det = 1$, $ZB^{-1} \ne -I$, at every $\alpha$).
Hence the image of $\langle B, Z\rangle$ in $\mathrm{PGL}_2(\C)$ is the orientation-preserving subgroup of the reflection group of the $(\alpha, \alpha, 0)$ triangle. It is not the pair of
\cite[Def.~4.4]{MGO20}, whose invariant $\operatorname{tr}(R_q^{-1}L_q)/\sqrt{\det}$ is $1$ at every $q$. At $\alpha = \pi/n$ the
group is the $(n, n, \infty)$ triangle group, and the triangle is Veech's fundamental domain $W(n)$ for his lattice $\Gamma_\epsilon(p)$, $n = 2p + \epsilon$, of the isosceles triangle with angles
$\pi/n, \pi/n$ \cite[Prop.~7.8]{Vee89}, which is the $(2, n, \infty)$ group and contains a conjugate of ours with index $2$. But $w = e^{i\varepsilon}$,
$\varepsilon = \pi - 2m\alpha$, is the triangle's own parameter and not a direction of flow, and we know no mechanism behind the
coincidence. If $z$ is a
primitive $n$-th root of unity, $z \ne -1$, then $f$, an affine map whose linear part $-B$ has finite order and which has a fixed
point ($I + B$ is invertible), has order $\operatorname{lcm}(2, n)$, and $Z^n = I$; so $V$ depends on the odd-place digits modulo
$\operatorname{lcm}(2, n)$ and on the $m_i$ modulo $n$. The lifted angles themselves are irrational for large $m$ \cite[Thm.~5.2]{FPC}.
\end{remark}

\begin{remark}[What the formula does and does not give]\label{rem:scope}
Corollary~\ref{cor:e2} extends to every order: each Taylor coefficient of the gluing curve is a rational function of finitely many
moments of the word at $z = 1$, and so is computed along the continued fraction, one digit at a time. We do not have a closed form
for $e_2$ in the digits beyond one block (Corollary~\ref{cor:oneblock}). The equation is
exact at every $\alpha$, but its root is the angle of a finite partition only for $m$ beyond the threshold of \cite[Thm.~1]{FPC}:
the other constraints of the partition, which the tiling form does not see, must hold too, and the renormalization acts on the
exponential sums, not on the partition itself at finite $\alpha$. The row $\vartheta^* = 1/j$ shows them at work. There the
identity of Example~\ref{ex:ST} holds at every $\alpha$, while the $j$ fans tile the leg at the root of \eqref{eq:ST} exactly when $m
\ge j + 1$ (folded when $m \le 2j - 2$) \cite[Thm.~A]{FPA}. At $m = j$ the equation has no root in the window, and for $m < j$ it can
have one, as at $(j, m) = (5, 2)$, at which no such tiling exists \cite[Rem.~4.5(b)]{FPA}. So the threshold of \cite[Thm.~1]{FPC} is at least
$j + 1$ at $1/j$, and no threshold is uniform on the class at scale $-1$. The product formula does not by itself extend the
lift to every panel.
\end{remark}

\begin{remark}[The lifted angles are units]\label{rem:unit}
At $K = -1$ the equation \eqref{eq:glue1m} is arithmetic. On $|z| = 1$, $\operatorname{Im}X = (X(z) - X(z^{-1}))/(2i)$ for $X$ with real
coefficients, and $\cot\alpha = i(z + 1)/(z - 1)$; so with $X := V_0(z) - z^{-m}V_1(z)$, \eqref{eq:glue1m} reads $(z + 1)(X(z) -
X(z^{-1})) + z - 1 = 0$. Let $m > \max(\deg V_0, \deg V_1)$. Multiplied by $z^m$ the equation is $P_m(z) = 0$ with $P_m \in
\Z[z]$ of degree $2m + 1$: the terms $z^m(z + 1)(V_0(z) - V_0(z^{-1}))$ and $z^m(z - 1)$ have exponents in $[1, 2m]$, and of
$z^m(z + 1)(z^mV_1(z^{-1}) - z^{-m}V_1(z))$ only $z^{2m + 1}V_1(0)$ and $-V_1(0)$ fall outside $[1, 2m]$. So $P_m$ has leading
coefficient $V_1(0)$ and constant coefficient $-V_1(0)$. And $V_1(0) = \pm1$: at $z = 0$, $B = \bigl(\begin{smallmatrix} 1 & 0 \\ -2 & 0 \end{smallmatrix}\bigr)$ and
$Z^{m_i}$ is $\operatorname{diag}(1, 0)$ or $I$, so the first coordinate of each partial word at $z = 0$ lies in $\{0, 1\}$ ($f$ maps
it to $1$ minus itself), and the outermost $f$ gives $V_1(0) = 2x - 1$ with $x \in \{0, 1\}$. Hence $e^{2i\alpha(m)}$ is an
algebraic unit for every $m > \max(\deg V_0, \deg V_1)$ beyond the threshold. It does not follow from \cite[Thm.~1.1]{BN},
which makes $\sigma := 4\cos^2\alpha$ a unit of the ring $\Z[\sigma]$, not an algebraic integer ($\sigma = \frac14$ is a unit of
$\Z[\frac14]$). The two combine: $\sigma = z + z^{-1} + 2$ is an algebraic integer, and once $\alpha/\pi \notin \Q$, which holds for
large $m$ \cite[Thm.~5.2]{FPC}, $\sigma^{-1} \in \Z[\sigma]$ by \cite[Thm.~1.1]{BN}; so $\sigma$ is an algebraic unit at these
angles.
\end{remark}

\begin{remark}[Where the single word stops]\label{rem:stop}
The tiling form (Lemma~\ref{lem:tiling}) needs only non-degeneracy and the member condition; the single word needs the cells to
run in one room of $T_G$, i.e.\ to follow one Aaronson--Keane walk \cite[Thm.~1]{TGII}. At finite points whose cells climb into a
second room, the second room's rotation is $\{\xi/3\}$, $\xi = 1/(2G)$ \cite[\S4]{TGII}, a Möbius image of $\xi$ of determinant
$3$, not digit-wise in its continued fraction, and a cell that re-enters the first room between excursions has an exponential sum that is a sum over its itinerary;
we have not found a single word in $\langle B, Z\rangle$ for these points.
\end{remark}

\section{Open problems}\label{sec:open}
\begin{enumerate}
\item \emph{Several rooms.} Room $j$'s walk renormalizes by $B$ along its own chain (Lemmas~\ref{lem:ralstonstat}
and~\ref{lem:flipstat} hold at every $\theta$). Is the alternating sum at a finite point with cells in several rooms a sum over
itineraries of products of per-room words?
\item \emph{The other constraints.} Each constraint of a cell is a partial sum of its exponential sum. Is there a product
formula for the slack of the constraints that decide whether the root of \eqref{eq:glue1m} is the angle of a finite partition in
a given panel?
\end{enumerate}

\appendix
\section{Computations}\label{app:computer}
No proof uses a computation except the symbolic simplification in the proof of Corollary~\ref{cor:oneblock}. The deposited programs check, in exact rational arithmetic at rational values of $z$:
Lemma~\ref{lem:pairwalk} against a direct simulation of the limit calculus ($169$ launches at $7$ values of $G$); Lemma~\ref{lem:Dz}
($400$ starts, each at two values of $z$), Lemma~\ref{lem:ralstonstat} ($400$ starts at random rational $\theta \in (0, \frac13)$, $257$
non-rung, on both sides of $\frac14$, and $143$ rung, each at two values of $z$) and Lemma~\ref{lem:flipstat} ($400$ starts, each at two values of $z$); Propositions~\ref{prop:odd} and~\ref{prop:block} and Remark~\ref{rem:whyZ} symbolically; the
word \eqref{eq:word} against the alternating sum of the cells' pairs at all class points of scale $-1$ with $Q \le 60$
($139$ points); Theorem~\ref{thm:K} at all class points of scales $0, 1, 2$ with digit sum at most $15$ ($357$ points); and
Example~\ref{ex:ST} symbolically and Remark~\ref{rem:F} at the corners $J \le 7$; Corollary~\ref{cor:e2} against the itinerary sum for $e_2$ of \cite{FPC} at all class points of
scale $-1$ with $Q \le 40$ ($79$ points) and of scales $0, 1$ with digit sum at most $13$ ($124$ points); Corollary~\ref{cor:oneblock} symbolically in $c$ and $m_1$, against the
itinerary sum at $16$ points, and its sign criterion at every $c \le 40$, $m_1 < 4c^3 + 50$; Remark~\ref{rem:unit} on every word with $n \le 2$, $c_{2i-1} \le 3$, $m_i \le 2$; and the cells and pairs of Figure~\ref{fig:copy} against
the rung and copy formulas. In floating point, the roots of \eqref{eq:glue1} agree with the zeros of the gluing gap $\gamma$
of \cite{FPC} to within $4 \cdot 10^{-11}$ at $\alpha = 0.02$ and $0.05$. Each check is paired with a control that must fail, and does: the flip with
$I_-$ in place of $I_+$, the Ralston step without the term $\kappa'$, the word without the shift $Z^m$, Theorem~\ref{thm:K}
without $\Phi_K$ or without $s_A$, Corollary~\ref{cor:e2} with $\Lambda(x)$ replaced by $x^3/3$, and Corollary~\ref{cor:oneblock} with $BX^*$ frozen at $z = 1$.
\emph{Code availability.} The programs and their outputs are deposited at \url{https://github.com/josh-boorstein/billiards},
directory \texttt{irrational\_beams/}, whose manifest maps each one to the statement it supports; \texttt{run\_glue.py} reruns
them and checks every printed figure. The version used here is release v1.11, archived at Zenodo as
\href{https://doi.org/10.5281/zenodo.25193866}{doi:10.5281/zenodo.25193866}.

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The exact computations of Appendix~\ref{app:computer} are done by code
deposited with the paper and enter no proof; the one symbolic simplification a proof uses (Corollary~\ref{cor:oneblock})
is reproduced by it. The author takes responsibility for its content.

\end{document}